\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,hmargin=1.12in,top=.99in,bottom=1.02in,headheight=23pt,headsep=.22in,footskip=.45in]{geometry}
\usepackage{booktabs,enumitem,tikz,graphicx,fancyhdr,titlesec}
\usetikzlibrary{calc,arrows.meta,positioning}
\definecolor{ink}{HTML}{114E62}
\definecolor{pop}{HTML}{A14024}
\definecolor{slate}{HTML}{435761}
\definecolor{rulecolor}{HTML}{ADC1C5}
\definecolor{wash}{HTML}{EDF5F5}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={Five Views of a Copied Triple}]{hyperref}
\pdftrailerid{}
\input{glyphtounicode}
\setlist{itemsep=2.5pt,topsep=2.5pt,parsep=2pt,leftmargin=1.55em}
\setlist[itemize]{label=\textcolor{ink}{\small\textbullet}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{first}{\fancyhf{}
\renewcommand{\headrule}{}\fancyfoot[L]{\sffamily\footnotesize\color{slate}Learned Response Labs\quad\textcolor{rulecolor}{/}\quad Manuscript}
\fancyfoot[R]{\sffamily\small\color{ink}\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\thesection}{.72em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{14pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt minus 1pt}{2pt}
\newcommand{\lead}[1]{\textbf{\textcolor{ink}{#1}}\quad}
\newcommand{\sketch}[2]{\par\smallskip{\small\textcolor{ink}{\textsf{\textbf{#1}}}\quad #2\par}\smallskip}
\makeatletter
\newcommand{\heading}[1]{\thispagestyle{first}
{\sffamily\footnotesize\bfseries\color{pop} SPARSE GRAPHS \enspace / \enspace STATISTICAL TESTING\par}
\vspace{-4pt}{\color{ink}\rule{\textwidth}{1pt}\par}\vspace{6pt}
{\sffamily\bfseries\color{ink}\fontsize{23}{26}\selectfont\raggedright #1\par}
\vspace{1pt}{\sffamily\large\color{ink}Optimal testing from anonymous radius-two neighborhoods\par}
\vspace{5pt}{\sffamily\color{slate}\begin{tabular}[t]{@{}l@{}}\@author\end{tabular}\hfill\@date\par}\@thanks
\vspace{7pt}}
\makeatother
\title{Five Views of a Copied Triple}
\author{Adam Guetz\thanks{Learned Response Labs. ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}. Email \href{mailto:learnedresponselabs@gmail.com}{\nolinkurl{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 31, 2026}

\newcommand{\bin}{\operatorname{Bin}}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\allowdisplaybreaks[1]
\newcommand{\HH}{\mathrm H}
\newcommand{\EE}{\mathrm E}
\newcommand{\K}{K_{2,3}}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\hits}{\mathcal R}
\newcommand{\Good}{\mathcal F}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\refA}{\cite{growth}}
\newtheoremstyle{plainbody}{5pt}{4pt}{\normalfont}{}{\sffamily\bfseries\color{ink}}{.}{.4em}{}
\theoremstyle{plainbody}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\partpage}[1]{\clearpage\section{#1}}
\newcommand{\accentbox}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{8pt}\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep}{#1}}\endgroup\par\smallskip}
\tikzset{vtx/.style={circle,inner sep=0pt,minimum size=4.5mm,draw=ink,line width=1pt,fill=white,font=\small},add/.style={line width=1.75pt,draw=pop},base/.style={line width=1pt,draw=ink}}
\newcommand{\bodyspacing}{\linespread{1.075}\selectfont}

\definecolor{shared}{HTML}{A5CDCB}
\newcommand{\masspanel}[3]{%
\begin{tikzpicture}[x=.593cm,y=9.2cm,every node/.style={font=\sffamily\footnotesize}]
  \node[anchor=west,font=\sffamily\bfseries\small,text=ink] at (-1.56,.339){#1};
  \node[anchor=east,text=slate] at (20.56,.339){Choose $\HH$ at #2 or more};
  \foreach \yy/\lab in {0/0,.10/.10,.20/.20,.30/.30}{
    \draw[rulecolor,line width=.32pt] (-.57,\yy) -- (20.57,\yy);
    \node[anchor=east,text=slate] at (-.62,\yy){\lab};
  }
  \foreach \idx/\phh/\pee in {#3}{
    \fill[shared] ({\idx-.33},0) rectangle ({\idx+.33},{min(\phh,\pee)});
  }
  \draw[slate,thick,densely dashed] ({#2-.5},-.006)--({#2-.5},.305);
  \draw[slate,thin] (-.57,0) -- (20.57,0);
  \foreach \idx in {0,2,...,20}
    \node[anchor=north,text=slate] at (\idx,-.004){\idx};
  \foreach \idx/\phh/\pee in {#3}{
    \fill[ink] (\idx,\phh) circle[radius=2pt];
    \draw[pop,fill=white,line width=.9pt] ($(\idx,\pee)+(-1.65pt,-1.65pt)$)
      rectangle ($(\idx,\pee)+(1.65pt,1.65pt)$);
  }
\end{tikzpicture}\par}
\begin{document}
\heading{Five Views of a Copied Triple}
\medskip
\lead{Abstract.}
Does a newcomer decide once whether to share a guide for its copied
links, or decide separately for each target? In a sparse growth model
these rules agree on every single link and every pair of links given
the past. We study $m$ uniform draws with replacement from one graph on
$n$ vertices. Each draw reveals a separately anonymized induced ball of
radius two. As the copying rate $r$ vanishes, with $m=o(n)$ and
$mr^3\to a\in(0,\infty)$, count the draws whose root lies on a $\K$.
For known chance parameter $\lambda$ and sharing parameter $\varphi$,
the limiting Poisson means are $(40/3)a\lambda^3\varphi^2$ and
$(40/3)a\lambda^3\varphi^3$, respectively. We give a proof candidate
that a single randomized procedure recovers the full report from
this Poisson count with vanishing total variation error under both rules.

\lead{Where to look.}
Suppose the newcomer $y$ copies three links from a guide $h$. Both
are now linked to $u,v,w$. Which roots can reveal the six edges?
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\sffamily\small},
 pt/.style={circle,draw=ink,fill=white,thick,minimum size=7mm,inner sep=0pt},
 chosen/.style={pt,fill=pop,draw=pop,text=white}]
\foreach \shift/\w/\titletext in {0/0/Center as root,7.21/1/Common neighbor as root}{
  \begin{scope}[xshift=\shift cm]
  \node[anchor=west,text=ink,font=\sffamily\bfseries\small] at (-.15,2.98){\titletext};
  \foreach \name/\x/\y in {h/.37/1.25,u/2.42/2.19,v/2.42/1.25,w/2.42/.31,y/4.47/1.25}
    \coordinate (\name) at (\x,\y);
  \foreach \j in {u,v,w}{\draw[ink,line width=1.15pt] (h)--(\j)--(y);}
  \foreach \name in {h,u,v,w,y}\node[pt] at (\name) {$\name$};
  \ifnum\w=0
   \node[chosen] at (y){$y$};
   \node[anchor=west,text=slate] at (-.15,-.50){Two possible roots};
  \else
   \node[chosen] at (v){$v$};
   \node[anchor=west,text=slate] at (-.15,-.50){Three more possible roots};
  \fi
  \end{scope}
}
\end{tikzpicture}
\end{center}
\vspace{-6pt}
{\small\color{slate}Orange marks the root. Letters explain the picture. Names and times are hidden. Extra edges are allowed.\par}

\accentbox{\textbf{\color{ink}Five chances to see one copy.}
Every pair of vertices in this pattern is at distance at most two.
The same six edges are visible from each of the five roots.
Using all five roles matches the limiting error of the center count
with two fifths as many draws.}

The center count in \refA\ gives the sample size scale. Can any other
feature improve the limiting test once all five roles count? To rule
this out, we reconstruct the rare views and the much larger collection
of ordinary views. The same reduction can fail on
four vertices, as shown on page~\pageref{finite}.

\partpage{The full report and the limiting experiment}
\label{model}\bodyspacing
Fix $\lambda>0$, $0<\varphi<1$ and a simple starting graph on
$k_0\ge\max(2,2\lambda)$ vertices. As in \refA, at each size $j$ choose
an old vertex $h$ uniformly as a guide and independently draw $\tau$.
Under arrival sharing ($\HH$), $\tau$ is Bernoulli with mean $\varphi^2$.
Under link sharing ($\EE$), $\tau=\varphi$. Given these choices and the past,
the newcomer $y=j+1$ links independently to old vertices $i$ with probabilities
\[
 p_i=\lambda/j+r\{\tau A_{ih}+(1-\tau)D_i/j\}.
\]
Here $A$ is the current adjacency matrix and $D_i$ the degree.
A target gets a chance link with probability $\lambda/j$. As disjoint
alternatives it copies the adjacency bit of $h$ with probability $r\tau$
or of a fresh uniform guide with probability $r(1-\tau)$. Otherwise it
receives no link. The rate $0<r<1/2$ is fixed during each history.
The start and parameters are known. Write $t_{b,g}=\E_g\tau^b$.
Averaging over $h$ gives the same single-link law. The two-link laws
agree since $t_{2,\HH}=t_{2,\EE}=\varphi^2$. For three targets
$t_{3,\HH}=\varphi^2$ and $t_{3,\EE}=\varphi^3$.

After growth to $n$, draw $m$ independent uniform roots with replacement,
independently of the graph. For each draw report the rooted isomorphism type of
the graph \emph{induced} on all vertices within distance two. Retain the order of
the draws. Hide all identities across draws, even for repeated roots. Take
\[
 n\to\infty,\qquad r\to0,\qquad m=o(n),\qquad mr^3\to a\in(0,\infty).
 \tag{1}\label{scale}
\]
In particular $m\to\infty$ and $nr^3\to\infty$, with no further rate
condition. Let $\hits$ be the types whose root belongs to a $\K$
subgraph. Only the six edges between the two parts are required. Count a draw just once even if it has
several copies or roles. Denote the number of hits by $X$.

\begin{theorem}\label{main}
Under \eqref{scale}, with $\mu_g=(40/3)\lambda^3t_{3,g}a$, the law of
$X$ under rule $g$ converges in total variation to $\Pois(\mu_g)$.
There is a single randomized map from a count to an ordered list of $m$
types which, applied to $\Pois(\mu_g)$, recovers the report law up to
$o(1)$ in total variation under either rule. The map may depend on $n$
and the known parameters. It uses no knowledge of $g$.
\end{theorem}

Consequently the optimal sum of errors converges to
\[
 \sum_{l=0}^\infty\min\big\{e^{-\mu_\HH}\mu_\HH^l/l!,\,
                              e^{-\mu_\EE}\mu_\EE^l/l!\big\}.
\]
Choose $\HH$ when $X\log(1/\varphi)>\mu_\HH-\mu_\EE$. Either decision at
a limiting tie attains the same limit. Replacing $a$ by $mr^3$ changes the
decision eventually only at a possible tie, where the limiting masses agree.

\sketch{Error convention.}{For a decision set $A$ favoring $\HH$, the error sum
is $1-(\PP_\HH(A)-\PP_\EE(A))$. Its minimum is one minus the total variation
distance. With equal prior probabilities the average probability of a mistake
is half the reported error sum. Shared labels, ages, larger radii and a graph
census are outside the statement.}

\partpage{Counting all five roles}\label{ex}
A root in a copy sees every required edge since the diameter of $\K$ is two.
Test the root as a center by seeking a second vertex with at least three common
neighbors. Test it as a common neighbor by seeking two of its neighbors
with at least two further common neighbors. Both tests use only the reported ball.

\lead{From copies to distinct vertices.}
Let $\mathcal K_n$ be the number of copies in the graph, with two unordered
centers and three unordered leaves. Write $c_g=(8/3)\lambda^3t_{3,g}$.
We use equation (6.3) and Lemma 19 of \refA.
Let $J_j$ count successful uses of the common option at step $j$.
Accidental matches of a fresh guide with $h$ are excluded.
Conditionally on the past, $h$ and $\tau$, we have $J_j\sim\bin(D_h,r\tau)$.
Put $Z_n=\sum_{k_0\le j<n}\binom{J_j}3$.
Then $Z_n/(nr^3)$ and $\mathcal K_n/(nr^3)$ tend to $c_g$ in $L^1$.
The number $A_n$ of steps with $J_j\ge3$ has the same limit after scaling,
since $0\le Z_n-A_n\le4\sum_j\binom{J_j}4$ with expectation $O(nr^4)$.

At each such step collect the guide, newcomer and the first three copied
neighbors in index order.
Let $S$ be the vertices collected before step $j$. By the third degree moment,
$\E\binom{J_k}3\le Cr^3$ at each step $k$, so $\E|S|\le Cjr^3$.
The newcomer is fresh. By a union bound over guides and triples, the
conditional probability that a qualifying step touches $S$ is at most
\[
 \frac{r^3}j\sum_{v\in S} B_v,\qquad
 B_v=D_v^3+\sum_{h\sim v}D_h^2.
\]
Indeed $v$ can be the guide or one of the copied neighbors. Also
\[
 \sum_v\bigg(\sum_{h\sim v}D_h^2\bigg)^2
 \le\sum_v\sum_{h\sim v}D_vD_h^4
 \le\sum_v\sum_{h\sim v}(D_v^5+4D_h^5)/5=\sum_vD_v^6.
\]
Thus $\E\sum_v B_v^2=O(j)$ by the sixth moment bound in \refA.
Cauchy--Schwarz bounds $\E\sum_{v\in S}B_v$ by
$(\E|S|\,\E\sum_v B_v^2)^{1/2}=O(jr^{3/2})$. The probability of touching
$S$ is $O(r^{9/2})$ per step. If $L_n$ counts touches and $U_n$ counts
distinct vertices on copies, $5A_n-4L_n\le U_n\le5\mathcal K_n$.
A touch still adds the newcomer. Therefore $U_n/(nr^3)\to5c_g$ in $L^1$.

\lead{From vertices to draws.}
Given the graph, $X$ has law $\bin(m,u_g)$ with $u_g=U_n/n$.
Its total variation distance to $\Pois(\mu_g)$ is at most
\[
 \min\{1,\;m u_g^2+|m u_g-\mu_g|\}.
\]
Couple each trial to a Poisson variable of the same mean at cost
$u_g(1-e^{-u_g})\le u_g^2$, then add an independent Poisson increment
to the smaller mean. Since $u_g\to0$ and $m u_g\to\mu_g$ in probability,
the displayed bound tends to zero in mean. This conditional estimate
will also enter the reverse comparison.

\partpage{How the three extra roles reduce error}\label{example}
The center count from Proposition~18 and Section~6 of \refA\ has
limiting mean $2ac_g$. The five-role mean is $5ac_g$. Retaining each
Poisson point independently with probability $2/5$ converts the second
experiment to the first. This strictly decreases total variation between
the laws. Even the zero output receives contributions of both signs in
the difference of the input masses, so cancellation is strict.
Replacing $m$ by $\lfloor 2m/5\rfloor$ in the five-role
test matches both center means in the limit.

\lead{A numerical example.}
Take $\lambda=1$, $\varphi=1/2$ and $a=3$. The likelihood ratio at count
$l$ is $2^l e^{-(\mu_\HH-\mu_\EE)}$ for the indicated pair of means.
In each row let $L$ be the corresponding Poisson count and $k$ the first
count favoring $\HH$.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Roots & Means $(\HH,\EE)$ & $k$ & $\PP_\HH(L<k)$ & $\PP_\EE(L\ge k)$ & Error sum\\
\midrule
Centers & $(4,2)$ & 3 & 0.23810 & 0.32332 & 0.5614268894\\
All five roles & $(10,5)$ & 8 & 0.22022 & 0.13337 & 0.3535923207\\
\bottomrule
\end{tabular}
\end{center}
\vspace{-4pt}
\begin{center}
{\sffamily\footnotesize\color{slate}
\tikz[baseline=-.55ex]\fill[ink](0,0) circle[radius=2pt];\enspace Arrival sharing
\hspace{1.6em}\tikz[baseline=-.55ex]\draw[pop,line width=.9pt](-1.65pt,-1.65pt)rectangle(1.65pt,1.65pt);\enspace Link sharing
\hspace{1.6em}\tikz[baseline=-.55ex]\fill[shared](-5pt,-3pt)rectangle(5pt,3pt);\enspace Smaller mass\par}
\masspanel{Centers}{3}{%
  0/0.01831564/0.13533528,%
  1/0.07326256/0.27067057,%
  2/0.14652511/0.27067057,%
  3/0.19536681/0.18044704,%
  4/0.19536681/0.09022352,%
  5/0.15629345/0.03608941,%
  6/0.10419563/0.01202980,%
  7/0.05954036/0.00343709,%
  8/0.02977018/0.00085927,%
  9/0.01323119/0.00019095,%
  10/0.00529248/0.00003819,%
  11/0.00192454/0.00000694,%
  12/0.00064151/0.00000116,%
  13/0.00019739/0.00000018,%
  14/0.00005640/0.00000003,%
  15/0.00001504/0.00000000,%
  16/0.00000376/0.00000000,%
  17/0.00000088/0.00000000,%
  18/0.00000020/0.00000000,%
  19/0.00000004/0.00000000,%
  20/0.00000001/0.00000000}
\masspanel{All five roles}{8}{%
  0/0.00004540/0.00673795,%
  1/0.00045400/0.03368973,%
  2/0.00227000/0.08422434,%
  3/0.00756665/0.14037390,%
  4/0.01891664/0.17546737,%
  5/0.03783327/0.17546737,%
  6/0.06305546/0.14622281,%
  7/0.09007923/0.10444486,%
  8/0.11259903/0.06527804,%
  9/0.12511004/0.03626558,%
  10/0.12511004/0.01813279,%
  11/0.11373640/0.00824218,%
  12/0.09478033/0.00343424,%
  13/0.07290795/0.00132086,%
  14/0.05207710/0.00047174,%
  15/0.03471807/0.00015725,%
  16/0.02169879/0.00004914,%
  17/0.01276400/0.00001445,%
  18/0.00709111/0.00000401,%
  19/0.00373216/0.00000106,%
  20/0.00186608/0.00000026}

{\sffamily\footnotesize\color{slate}Number of qualifying draws\par}
\end{center}
\vspace{-5pt}
\sketch{Reading the figure.}{Each bar reaches the smaller of the two
probabilities at that count. Left of the dashed line, its height is an
error under $\HH$. Right of the line it is an error under $\EE$.
The sum of all heights is the limiting error sum. Each tail above 20 has
mass below $0.0016$. The table includes the tails and rounds each entry
separately.}

\partpage{Reconstructing the report from a count}
Let $\mathcal B$ be the countable space of finite radius-two types.
For graph $G$, write $p_G$ for the proportions of all rooted types.
The report has conditional law $p_G^{\otimes m}$. This identity is exact
even with replacement and intersecting balls. It relies on the separate
anonymization.

Let $G_\HH,G_\EE$ be graphs with the specified marginal laws. We will
couple them. Write $p_g=p_{G_g}$, $u_g=p_g(\hits)$ and let $q_g$ and $s_g$ be
the normalized restrictions to $\hits$ and its complement, respectively.
On an empty part choose any fixed probability on that part. For probabilities
on the same countable set put
$H^2(p,p')=\sum_x(\sqrt{p(x)}-\sqrt{p'(x)})^2$.
The following two comparisons suffice, with convergence in probability.
\begin{align}
 \TV(q_\HH,q_\EE)&\longrightarrow0, \tag{2}\label{hitcond}\\
 m H^2(s_\HH,s_\EE)&\longrightarrow0. \tag{3}\label{othercond}
\end{align}
\lead{One procedure for both rules.}
Given only a count $l$, do the following.
\begin{enumerate}
\item If $l>m$, return a fixed list. Otherwise select $l$ positions uniformly
from all subsets of that size.
\item Grow one fresh graph using arrival sharing. Form $q_\HH$ and $s_\HH$
from this same graph.
\item Draw the types at the selected positions independently from $q_\HH$.
Fill every other position independently from $s_\HH$.
\end{enumerate}
Conditional on the original graph of rule $g$, a count of law
$\bin(m,u_g)$ and uniform positions followed by draws from $q_g,s_g$
recover the report exactly. Replacing the count by an independent
$\Pois(\mu_g)$ draw costs $o(1)$ on average by Section~\ref{ex},
including the fallback for overflow. Under $\EE$ the further cost of
using the coupled $\HH$ graph, at count $l\le m$, is at most
\[
 \min\{1,\ l\TV(q_\HH,q_\EE)+\sqrt{m H^2(s_\HH,s_\EE)}\}.
\]
The count is independent of the graphs. Couple hits one at a time.
For the rest use $\TV\le H$ and the product bound for squared Hellinger
distance. For fixed $l$ this
bounded cost tends to zero in mean by \eqref{hitcond}--\eqref{othercond}.
Truncate the Poisson tail and then let the truncation grow. This yields one
inverse for both rules. Total variation contracts under the count map and
under its approximate inverse, giving the claimed optimal error. The test itself uses only the root checks on
page~\pageref{ex}.

\accentbox{\textbf{\color{ink}Why two comparisons?}
A bounded number of hits lets us compare their conditional laws directly.
Among the many other draws, a change to $O(nr^3)$ balls could still have a
nonvanishing cost. We isolate the shapes whose frequencies are high enough
to absorb those changes in squared Hellinger distance.}

\sketch{Finite check.}{The six-vertex graphs give 156 distinct pairs of
lists of hit and non-hit types, retaining multiplicities. For each pair and
one, two or three draws, \texttt{checks/inverse.py} combines the exact binomial
count with uniform positions and the two conditional laws. All 468 results
match direct enumeration. The Poisson replacement needs the limit argument.}

\partpage{The graph of chance links}
For a graph $G$, let $N_G(v)$ be the neighbor set of $v$ and $B_d(v;G)$
the ball induced by vertices at distance at most $d$. Write $G_j$ for the
graph at size $j$ and $C_j$ for the subgraph consisting of the start and the
chance links through size $j$. At each target choose chance
independently with probability $\lambda/j$. On a miss consult a guide with
probability $r/(1-\lambda/j)$, and if consulted use the common guide with
probability $\tau$, otherwise an independent uniform guide for that target.
A consultation copies the old adjacency bit. Thus the edges of $C_n$ outside
the start are independent. The copying decisions are fresh at each arrival.

We use \emph{anchors}, a bounded number of vertices sampled independently
of the underlying graph construction. For fixed $\eta>0$ their joint law
will have density bounded by a constant depending on $\eta$ relative to
independent uniform indices. For example choose $j$ uniformly among
$\eta n\le j<n$, take $y=j+1$ and choose finitely many guides independently
from $1,\ldots,j$. Each marginal position may have nonuniform age.

\begin{lemma}\label{forest}
At any fixed radius the balls of these anchors in the chance graph are,
with probability tending to one, disjoint trees, with sizes bounded in
probability. The same balls are unchanged upon adding the ordinary copying
links. This also holds for a deterministic choice of the growth rule at
each step, even one that depends on the sampled index $j$.
\end{lemma}
\begin{proof}
Use an upper graph $G^+$ with the same chance links. On a consultation
accept a link if either the common or the fresh guide is adjacent to the
target in $G^+$. This graph dominates all choices of rule, including a
chance-only arrival at $y$. Its distribution need not depend on the anchors.
Given the upper past and the common guide, the target bits are independent
with probabilities at most
$\lambda/j+r(A_{ih}^++D_i^+/j)$. By monotonicity this is dominated by the
model at rate $2r$ with $\tau=1/2$, valid eventually. Lemmas~5 and~6 of \refA\ therefore give bounded moments of every fixed
order for a uniform vertex's ball size. Indeed each such power is bounded
by a sum of counts of bounded walks joined at the root. The expected number
of extra edges beyond $C_n$ is $O(nr)$ by the first moment bound.

For any set $V$ of vertices, the fraction of roots within distance $d$ of it
is at most $n^{-1}\sum_{v\in V}|B_d(v)|$. By Cauchy--Schwarz its expectation
is $O_d(\sqrt{\E|V|/n})$, with no independence assumption on $V$.
Apply this to the endpoints of the extra edges. For the chance graph,
discard vertices of index at most $\delta n$ at cost $O_d(\sqrt\delta)$
for a uniform ball. On the remaining vertices every edge probability is
at most $\lambda/(\delta n)$, so the expected number of cycles of length
at most $2d+1$ is $O_{d,\delta}(1)$. A cycle in a radius-$d$ ball produces
such a cycle by a breadth-first tree. Apply the same set bound and then
send $\delta$ to zero. Two uniform balls meet with probability $O_d(1/n)$
by the radius-$2d$ moment bound. Bounded density transfers all assertions.
\end{proof}

\partpage{Adding two or three prescribed edges}\label{add}
Fix $0<\eta<1$ and $b=2$ or $3$. For $\eta n\le j<n$, $y=j+1$, old vertex $h$ and
$b$-element subset $T\subset N_{C_j}(h)$, put $V=\{y,h\}\cup T$.
Given the chance graph, add all $b$ links from $y$ to $T$.
Denote by $F_x(C_n,j,h,T)$ the number of vertices of $V$ with rooted type
$x$ after this addition. Write $F_*$ for the total $b+2$.

Let $I_{j,h,T}$ be the event that the actual common guide is $h$ and
each target in $T$ consults it, with no restriction on other targets.
Since the old chance edges are present, these consultations succeed.
Define two random quantities, with the sums below over $j,h,T$ as above.
\begin{align*}
 Y_{b,x} &=\sum_{j,h,T}\ind_{I_{j,h,T}} F_x(C_n,j,h,T),\\
 V_{b,x}(C_n)&=\frac1n\sum_{j,h,T}
 \frac{\ind_{\{N_{C_n}(y)\cap T=\varnothing\}}}
 {j(1-\lambda/j)^b}\,F_x(C_n,j,h,T).
\end{align*}
The condition in the second line excludes chance selection at a prescribed
target. It is needed for the exact identity
\[
  \E_g[Y_{b,x}\mid C_n]=nr^b t_{b,g} V_{b,x}(C_n).
  \tag{4}\label{chancecond}
\]
Indeed, given all the chance bits, the probability of consulting the common
guide at a remaining site is $r\tau/(1-\lambda/j)$. We must first multiply
the $b$ probabilities at fixed $\tau$, then average over $\tau$.
Conditional on $C_n$ the terms grouped by arrival are independent, since
$T$ and $F_x$ are then fixed and the consultation variables come from
independent rows. For
a fixed guide the square of the contribution is at most $(b+2)^2$
times the number of ordered pairs of subsets that both succeed. Each pair
needs at least $b$ consultations, with probability at most $(2r)^b$.
Averaging the bound $D_h^{2b}$ on their number over uniform guides and the
graph gives $\E\Var(Y_{b,x}\mid C_n)=O(nr^b)$.

\begin{lemma}\label{addlem}
For each fixed $\eta\in(0,1)$ and type $x$ (or $*$), under either rule,
\[
 \frac{Y_{b,x}}{nr^b}- t_{b,g}\E V_{b,x}(C_n)\longrightarrow0
 \quad\text{in }L^1.
\]
The numbers $\E V_{b,x}(C_n)$ are common to both rules.
\end{lemma}

Only concentration of $V_{b,x}$ remains, since $nr^b\to\infty$.
The next argument shows why we do not need to compute a limiting
distribution of types for the chance graph.

\accentbox{\textbf{\color{ink}An example of the weight.}
Take $j=4,\lambda=1,r=1/5,\varphi=1/2$ and $b=2$. Given two zero chance bits,
the probability of drawing a specified guide and consulting it at both sites is
$\tfrac14(4/15)^2\tfrac14=1/225$ under either rule. With either chance
bit one it is zero. Before observing these bits it is $1/400$.}

\partpage{Concentration and the effect of other links}\label{resample}
\begin{proof}[Proof of Lemma~\ref{addlem}]
Resample one entire chance row independently. With probability at least
$1-O(n^{-A})$ both maximum degrees are at most $L=C_A\log n$.
This follows by applying the exponential moment at argument one to each sum
of independent indicators of mean $O(1+\log n)$, then taking a union bound.
Only $O(L)$ edges change. A summand can change only if $h$ or $y$ is
within bounded distance of a changed endpoint in the union of the two
graphs. Indeed $T$ consists of neighbors of $h$. The radius-two views
after inserting the edges use only the old radius-three views of $y,h$
and edges among the involved vertices. Even detecting a changed boundary
edge requires a nearby endpoint.

The number of such pairs $(y,h)$ is at most $n$ times a fixed power of $L$,
up to a constant. Each has at most $2L^b$ choices from the two graphs combined,
and each contribution costs $O_\eta(n^{-2})$. The change in $V_{b,x}$
is therefore $O_\eta((1+\log n)^c/n)$ for a fixed $c$. Off the degree event
$V_{b,x}=O_\eta(n^b)$ deterministically. Taking $A>2b+3$ and summing the
expected squared changes over the $n$ independent rows gives $o(1)$.
The variance bound by resampling independent coordinates gives the result.
\end{proof}

\lead{The replacement at a specified arrival.}
For $j\ge\eta n$ compare a row with a bounded number of prescribed
entries to a chance-only row. The remaining entries have probabilities
$\lambda/j+r(s A_{ih}+(1-s)D_i/j)$ for a fixed $s\in[0,1]$, conditionally
independent. They can be coupled to agree with all remaining chance bits
except with probability at most $r(D_h+\bar D_j)$, where $\bar D_j$ is the
old mean degree. If needed, the chance bits at the prescribed sites in
an unconditioned reference row are all zero except with probability
$O_\eta(1/n)$. This coupling also compares a row conditioned on consultation
at the specified targets to a fresh chance row. In that case $s$ has
its law tilted by $s^b$, and the displayed bound is uniform in $s$.

After changing $d$ edges at $y$, use the same consultation choices in the two
continuations. Before the first new discrepancy the chance of a different
link at size $k$ is at most $2rd/k$ by the union bound over the two ends of
every differing edge. Through size $n$ the cost is $O_\eta(rd)$.
Thus prescribed links can be added \emph{after} ordinary growth for the
local comparisons, apart from a small error. We specify the weights in
that error next.

\accentbox{\textbf{\color{ink}Cost for a late insertion.}
For $j\ge\eta n$ and at most three forced sites, the three error probabilities
above sum to at most
\[
 r(D_h+\bar D_j)+3\lambda/j+6r\sum_{k=j+1}^{n-1}1/k.
\]
The degrees here refer to the common past. The last term is $O_\eta(r)$.
A uniform global estimate down to the first arrival would lose this bound.}

\partpage{Which copies give reliable marks?}
\label{reliable}
Call a successful choice in $Y_{b,*}$ reliable when each of its $b+2$
rooted types agrees with the corresponding type in the actual graph and
the only cycles seen are those of the single $\mathrm K_{2,b}$ with
trees attached to individual vertices. There is exactly one $\mathrm K_{2,b}$
in each such view. Denote the restriction of $Y_{b,x}$ to these choices
by $Y_{b,x}^{\,o}$.

\begin{lemma}\label{reliablelemma}
For fixed $\eta$ the expected loss $Y_{b,*}-Y_{b,*}^{\,o}$ is $o(nr^b)$.
For $b=3$, the mass on types with more than $M$ vertices after division
by $nr^3$ tends to zero in mean as $n\to\infty$ and then $M\to\infty$.
\end{lemma}
\begin{proof}
For an individual $j,h,T$ expose the past, and force the event $I_{j,h,T}$
at cost $r^b t_{b,g}/j$. This is before exposing the chance bits at $y$.
The forced chance bits are zero. The conditional distribution of $\tau$
is tilted by $\tau^b/t_{b,g}$. Given this variable, choices at unforced sites
retain the usual independent laws. Make a reference continuation of that past with
a fresh chance-only row at $y$, sharing the chance bits away from $T$
and sharing all later choices. It is independent of the forced guide and
subset given the past, in the sense that its conditional law is the same
for every choice. It is dominated by $G^+$ as in Lemma~\ref{forest}.

Outside the errors of Section~\ref{resample} the reference chance bits at $T$ are zero
and the two growths differ just by the $b$ prescribed links. The chance
graph used to evaluate $F_x$ then also agrees with the reference chance
graph. If the radius-six balls of $y,h$ in the reference graph are
disjoint trees equal to their chance balls, adding the links joins
the two trees by edges to $b$ distinct neighbors of $h$. On all the
required views this gives exactly the stated core and its trees.
The radius bound leaves room for seeing all edges within the smaller views.

For clarity, sum the errors after dividing by $nr^b$. This averages over
$j$ with weight $1/n$, over a uniform $h\le j$, and sums over at most
$(D_h^+)^b$ subsets, where $D_h^+$ denotes the degree of $h$ in $G^+$. This weight has
bounded second moment by Lemma~\ref{forest} and the degree bound. The
row and continuation errors are $o(1)$ after weighting by the same moment
bounds. Cauchy--Schwarz makes the exceptional forest event negligible by
Lemma~\ref{forest}, without independence of the weight and the event.
The same reasoning gives the size tail since the two reference balls
are tight and contain all the necessary vertices after insertion.

In detail, let $W=(D_h^+)^b$ and let $A$ be the event that the two
reference balls together have more than $M$ vertices or fail the forest
condition. The averaged loss from these choices, scaled as above, is at most
$(b+2)(\E W^2)^{1/2}\PP(A)^{1/2}$ with $j,h$ drawn as in Lemma~\ref{forest}.
The factor $t_{b,g}$ and the fraction of late arrivals are both at most one.
This bound also explains why one can let $M$ grow \emph{after} taking the
upper limit in $n$.
\end{proof}

\partpage{The rare shapes and the ordinary ones}
\label{freq}
Each reliable contribution uses distinct root vertices across copies for
a given $b$. A root on two different cores would see both in its radius-two
ball. A core counted in two ways with the same edges would have the same
latest vertex $y$, the same opposite guide and the same chosen neighbors.
This holds for a square too, since opposite vertices on the square are
specified by the latest vertex.

\lead{The rare shapes.}
Let $N_{g,x}=n p_g(x)$. For $x\in\hits$ these counts dominate
$Y_{3,x}^{\,o}$. The total excess on $\hits$ is bounded by
$5\mathcal K_n-Y_{3,*}^{\,o}$. Its expectation is $O(\eta nr^3)+o_\eta(nr^3)$.
To see this, use the other-copy bound in Section~\ref{ex}, and charge
omitted early copied triples by their expected number $O(\eta nr^3)$.
At later steps the successful copies missing from the chance-based list
have expected number at most
\[
 r^3 \sum_{j=\lceil\eta n\rceil}^{n-1}\E\left[\frac1j\sum_{h\le j}
 \left\{\binom{D_h(G_j)}3-\binom{D_h(C_j)}3\right\}\right]=o(nr^3).
\]
An extra edge touches a uniform vertex with probability $O(r)$, and
Cauchy--Schwarz and the sixth moment bound control the difference.
Lemma~\ref{reliablelemma} accounts for the rest.

Thus for either $g$ the vector $(N_{g,x}/(nr^3 t_{3,g}))_{x\in\hits}$
is within $O(\eta)+o_\eta(1)$ in expected $\ell^1$ distance of the
\emph{same deterministic vector} $(\E V_{3,x})_{x\in\hits}$. Indeed, first
take finitely many coordinates in Lemma~\ref{addlem}, then use the size tail
for $Y$ and its expectation. The vectors of actual counts have total
mass tending to $(40/3)\lambda^3>0$ in this normalization. Letting $\eta$
decrease gives \eqref{hitcond} under \emph{any} coupling of the two graphs.

\lead{Ordinary shapes.}
For every fixed tree type $x$, the
proportion $p_g(x)$ exceeds a positive constant with probability tending
to one. For each fixed type consisting of a single square with trees
attached, $p_g(x)$ exceeds a positive constant times $r^2$ with probability
tending to one. Constants can depend on $x$. The next page gives the details.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
A fixed shape & Mass used in the proof & Comparison\\
\midrule
Tree & At least $c_x$ & Square roots\\
One square and trees & At least $c_xr^2$ & Square roots\\
A hit & $O_{\PP}(r^3)$ & Conditional law\\
\bottomrule
\end{tabular}
\end{center}
\sketch{The remaining types.}{These include triangles and views with more
than one core. We do not need their frequencies. The coupling in
Section~\ref{tail} estimates how much they change between the rules.}

\partpage{Putting mass under a given shape}\label{lower}
A finite rooted radius-two type is itself a possible whole component.
First consider a tree of size $v$. Give its vertices distinct indices
strictly above $\lceil n/2\rceil$. The chance that its prescribed edges
are present is at least $(\lambda/n)^{v-1}$. All other edges incident to
those vertices can be excluded at cost bounded below by a positive constant
depending on $v,\lambda$. Indeed at most $vn$ choices are excluded, each
with probability of inclusion at most $2\lambda/n$. Dividing by automorphisms
costs at most $v!$. Thus the expected number of roots of this type in $C_n$
is at least a constant times $n$. Their fraction concentrates by the row
resampling proof in Section~\ref{resample}, now with only a single anchor and no subsets.
By Lemma~\ref{forest} the expected fraction of changed balls on adding the
copying links is $o(1)$. This proves the tree assertion.

For a square with trees attached the root must be on the square. Otherwise
the opposite corner is at least three steps away. Name one square vertex $y$,
its opposite $h$ and the others $T$. Remove the two edges of the square
incident to $y$. There remain two trees, possibly including an isolated
vertex. Take $\eta=1/2$ and give the $v$ vertices distinct indices in the
same range, with $y$ latest among the four corners. There are at least
a constant times $n^v$ choices. Require these two isolated tree components
in $C_n$. The probability is at least a constant times $n^{-(v-2)}$, with
the same exclusion argument. The summand of $V_{2,x}$ at these $y,h,T$
is then at least $n^{-2}$ since adding the two missing links restores
the chosen type at a core vertex. Multiplicity of this counting is bounded
by $v!$ since the two components are specified by $y$ and $h$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.96cm]
\foreach \shift/\step in {0/0,6.7/1}{
  \begin{scope}[xshift=\shift cm]
  \foreach \id/\x/\y in {h/1/1,y/3.03/1,i/2.02/1.64,j/2.02/.36,a/0/1.48,b/4.08/1.47,c/4.08/.48}
    \coordinate (\id) at (\x,\y);
  \draw[base] (a)--(h)--(i) (h)--(j) (b)--(y)--(c);
  \ifnum\step=1
    \draw[add] (i)--(y)--(j);
    \node[font=\sffamily\small,text=ink] at (2.02,-.26){Square after insertion};
  \else
    \node[font=\sffamily\small,text=ink] at (2.02,-.26){Two chance components};
  \fi
  \foreach \id in {a,b,c,i,j}\node[vtx,minimum size=3.1mm] at (\id) {};
  \foreach \id in {h,y}\node[vtx,minimum size=5.4mm] at (\id) {$\id$};
  \end{scope}}
\draw[-{Stealth[length=2.8mm]},slate,line width=1pt] (4.7,1)--(6.04,1);
\end{tikzpicture}
\end{center}

It follows that $\E V_{2,x}$ is bounded below by a positive constant.
Lemmas~\ref{addlem} and \ref{reliablelemma}, and the absence of multiple
counting of reliable roots, give the $r^2$ assertion, using $nr^2\to\infty$
and $t_{2,g}>0$.

\accentbox{\textbf{\color{ink}Why squares need attention.}
If two empirical probabilities differ by $O_{\PP}(r^3)$, and each exceeds
$c_x r^2$ with high probability, their squared root difference is
$O_{\PP}(r^4)$. Multiplication by $m=O(r^{-3})$ still gives a vanishing
error. This step would fail for a shape of frequency only $r^3$. We use
it on a fixed finite list of ordinary shapes, never uniformly over $x$.}

\partpage{Bounding changes outside a finite list}\label{tail}
Let $\Good_M$ be the types of size at most $M$ whose graph is a tree, a
square with trees attached, or a $\K$ with trees attached. Each attached
tree meets the core in just one vertex. These three graph forms are closed
under connected subgraphs. Indeed any cycle in the last core uses both centers
and two of the common neighbors. A second distinct cycle requires the
whole core. A radius-two type with that whole core has its root on the
core, by the distance to a farthest corner. Thus the non-hit types
in $\Good_M$ are exactly the ordinary shapes of Section~\ref{lower}.

\begin{lemma}\label{changes}
There is a coupling, independent of both cutoffs $M$ and $\eta$, for which
\[
 \E\sum_x|N_{\HH,x}-N_{\EE,x}|=O(nr^3),\qquad
 \lim_{M\to\infty}\limsup_n
 \frac{\E\sum_{x\notin\Good_M}|N_{\HH,x}-N_{\EE,x}|}{nr^3}=0.
\]
\end{lemma}

\lead{A single changed arrival.}
Use the coupling in Section~5 of \refA. Interpolate between the rules
by changing the rule at one arrival $y=j+1$ at a time. Use arrival sharing before that arrival and link sharing after it.
The past is shared.
Maximally couple the two new rows $R,R'$. Let $D$ be their disagreement
event. On $D$ compare each graph $J$ to a lower graph with the new row
empty. All continuations use the same guides, choices and chance bits.
The lower graph stays a subgraph of both. Mark the edges of $J$ missing
in the lower graph. On $D^c$ set the lower graph equal to the common graph.

Compare histograms through the lower graph. A changed ball contributes
at most two to the $\ell^1$ difference. For the tail it contributes only
if the larger ball is outside $\Good_M$, by the closure of the three
graph forms. Gluing consecutive comparisons using their common intermediate
graph laws allows us to add these bounds.

\lead{Marked walk bounds used below.}
For either larger graph, each fixed tree with a specified edge required
to be marked has at most
\[
 C r^3 (n/j)^{1/2} \tag{5}\label{markedtree}
\]
expected homomorphisms into the final graph. At the changing arrival the
bound is $C r^3$ without the growth factor. These are the marked forest
bounds of Lemmas~16 and~17 of \refA\ for trees of at most five edges.
In particular the number of changed balls is bounded by walks of length
at most two followed by a marked edge, including an edge at the boundary.
Summing \eqref{markedtree} gives the first assertion. For the second, indices $j<\eta n$
cost at most $C\sqrt{\eta}\,nr^3$ in total.

\sketch{Why the boundary matters.}{In a five-cycle rooted at any vertex,
the edge opposite the root joins two vertices at distance two. Deleting
that edge changes the reported graph even though the set of vertices stays
the same. This accounts for walks with two steps \emph{before} a marked
edge.}

\partpage{The shape seen from a changed arrival}\label{shape}
We now work at $j\ge\eta n$. For either larger graph $J$, the probability of
\[
 D\quad\text{and}\quad
 B_5(y;J)\ \text{outside the three graph forms of size at most }M
 \tag{6}\label{bad}
\]
is small after averaging $j$. Here we test the underlying graph forms in
Section~\ref{tail}, without imposing radius two. More precisely the sum
of \eqref{bad} divided by $nr^3$ tends to zero when first $n$ and then $M$
tend to infinity, for each fixed $\eta$.

\lead{The positive expansion.}
Given the past, let $w(x)$ be the conditional probability of the bad shape
after continuing from row $x$. The marginal mass of $R=x$ on disagreement
is at most the absolute difference of the two row masses at $x$. The same
applies to $R'$. Lemma~4 of \refA\ therefore bounds
\eqref{bad} conditionally by
\[
 \frac{r^3}{j}\sum_{h=1}^j\int_0^1\chi(s)
 \sum_{i_1,i_2,i_3}^{\ne}\prod_{\ell=1}^3(A_{i_\ell h}+D_{i_\ell}/j)
 \sum_{z\in\{0,1\}^3}\E_{h,s}\big[w(R^{\mathbf i,z})\big]\,ds .
\]
The sum runs over ordered triples of distinct targets. Their bits are
overwritten by $z$, and
the remaining row is independent over targets at the probabilities on
page~\pageref{model} with $\tau=s$ and guide $h$.
The bounded weight $\chi(s)=(\varphi^2(1-s)^2-(\varphi-s)_+^2)/2$ is
nonnegative. This estimate retains the factor $r^3$ before any rare
configuration is discarded.

Expand each $D_i/j$ as the average of $A_{ig}$ over a \emph{separate}
uniform old guide $g$. Thus, after removing $r^3$, there are only finitely
many sums. The common guide supplies up to three distinct neighbors.
Every other guide supplies just one. Dropping the distinctness condition
for an upper bound on the number of choices gives a product of at most
three degrees. Its second moment is uniformly bounded on average,
even with repetitions, by H\"older and the sixth moment.

\lead{Local form.}
Use Section~\ref{resample} with the three prescribed bits and a chance-only
reference row at $y$. The anchors are $y,h$ and the separate guides.
Given the past and guides, the reference row and its continuation have
the same law for every choice of targets. The probability of a bad
reference forest is thus common to those choices. Summing the coupling
errors of Section~\ref{resample} over the choices as in
Section~\ref{reliable} costs $o_\eta(1)$ on average after removing $r^3$.

\begin{center}
\begin{tikzpicture}[x=.98cm,y=.8cm]
\foreach \shift/\counted/\txt in {0/1/One link,4.7/2/Two links,9.4/3/Three links}{
 \begin{scope}[xshift=\shift cm]
 \coordinate (h) at (0,1); \coordinate (y) at (3,1);
 \foreach \i in {1,2,3}{
   \coordinate (v\i) at (1.5,2.68-.84*\i);
   \draw[base] (h)--(v\i);
   \ifnum\i>\counted\else\draw[add] (v\i)--(y);\fi
 }
 \foreach \i in {1,2,3}\node[vtx,minimum size=3mm] at (v\i) {};
 \foreach \i in {h,y}\node[vtx,minimum size=5.5mm] at (\i){$\i$};
 \node[font=\sffamily\small,text=ink] at (1.5,-.53){\txt};
 \end{scope}}
\end{tikzpicture}
\end{center}

\partpage{Why a rare bad arrival has a small total cost}
By Lemma~\ref{forest}, the radius-seven reference balls of the anchors
are disjoint trees of tight sizes, apart from a cost tending to zero in
the stated order of limits. This remains true with the degree weight of
Section~\ref{shape} by Cauchy--Schwarz. Inserting one edge to a neighbor
of a separate guide joins two trees. Inserting $l$ edges to distinct
neighbors of $h$ makes a tree for $l=1$, a square for $l=2$ and a $\K$
for $l=3$. For $l=0$ that tree stays separate. Extra branches are trees.
Every inserted edge meets $y$. A shortest path from $y$ of length at
most five either stays in the reference graph or uses one added edge
first, leaving at most four steps from a neighbor of an anchor.
The radius-seven neighborhoods cover the required induced edges and
exclude extra links between the smaller trees. This proves the claim
about \eqref{bad}.

\lead{Converting probability to an expected number of roots.}
A large changed row could affect many roots. The following estimate
keeps that size bias. Write $M_0$ for the initial number of marked edges
and $M_1$ for the number added later on this side of the comparison.
By \eqref{markedtree} at birth,
$\E M_0^2\le C r^3$, using the two-edge star since all marks then meet $y$.
Conditional on the current marks, the expected increment at size $k$
is $2r(M_0+M_1(k))/k$, by summing the probabilities of copying each
marked adjacency. For $j\ge\eta n$ this gives
\[
 \E M_1=\E M_0\bigg\{\prod_{k=j+1}^{n-1}(1+2r/k)-1\bigg\}
 \le \E M_0^2\,(\eta^{-2r}-1)=O_\eta(r^4).
\]

Let $F_j$ be the union of \eqref{bad} and $\{M_1>0\}$. Off $F_j$, if a ball differs
from the lower graph then it contains an endpoint of an initial marked
edge within two steps. Thus it is contained in $B_5(y;J)$, so contributes
nothing to the tail. On $F_j$ we have
\[
 \E[\ind_{F_j}(M_0+M_1)]\le
 (C r^3\PP(F_j))^{1/2}+O_\eta(r^4).
\]
For an oriented mark $e$, let $W_e$ be the number of walks of lengths
zero through two ending at its first endpoint. Joining two walk branches to that endpoint of one distinguished edge
gives $\E\sum_e W_e^2=O_\eta(r^3)$ by \eqref{markedtree}. Homomorphisms allow all coincidences.
Cauchy--Schwarz over oriented marks and probability bounds the expected
tail cost by
\[
 2\Big(2\,\E[\ind_{F_j}(M_0+M_1)]\ \E\sum_e W_e^2\Big)^{1/2}.
\]
In particular, set $f_j=\PP(F_j)/r^3$. The last display is at most
$C_\eta r^3(f_j^{1/4}+\sqrt r)$. Averaging over late $j$ replaces
$f_j^{1/4}$ by at most the fourth root of the average of $f_j$.
By \eqref{bad} and the bound on $M_1$ this average tends to zero in the two
limits. Finally let $\eta\downarrow0$ for the early terms. This proves
Lemma~\ref{changes}.

\partpage{Finishing the comparison}\label{finish}
Use the coupling of Lemma~\ref{changes}. Throughout we take $n\to\infty$,
then $M\to\infty$, then $\eta\downarrow0$. For $x\notin\hits$, the
conditional probability of type $x$ is $s_g(x)=p_g(x)/(1-u_g)$ on
the event $u_g<1$. Since $u_g=O_{\PP}(r^3)$, replacing square roots
of $p_g$ on these coordinates by square roots of $s_g$ costs
$(1-\sqrt{1-u_g})^2=O_{\PP}(r^6)$ in squared norm. After multiplication
by $m$ this tends to zero.

For every fixed $M$, the non-hit coordinates in $\Good_M$ form a finite
list. The change in each $p_g(x)$ is $O_{\PP}(r^3)$ by Lemma~\ref{changes}.
Section~\ref{lower} gives a lower bound of order at least $r^2$ with high
probability for each entry. Therefore
\[
 m\sum_{x\in\Good_M\setminus\hits}
 \big(\sqrt{p_\HH(x)}-\sqrt{p_\EE(x)}\big)^2
 \le m\sum_{x\in\Good_M\setminus\hits}
 \frac{(p_\HH(x)-p_\EE(x))^2}{p_\HH(x)+p_\EE(x)}
 =O_{\PP,M}(mr^4)=o_{\PP}(1),
\]
with zero over zero read as zero. On the remaining coordinates the
squared difference is at most the absolute difference. The expected
cost after multiplication by $m$ is bounded by
\[
 \frac mn\,\E\sum_{x\notin\Good_M}|N_{\HH,x}-N_{\EE,x}|.
\]
Its upper limit tends to zero with $M$ by Lemma~\ref{changes}. Markov's
inequality and the triangle inequality in square-root coordinates now give
\eqref{othercond}. Together with Section~\ref{freq} and the construction
on page~\pageref{hitcond}, this completes the proof of Theorem~\ref{main}.
\hfill$\square$

\lead{What the argument avoids.}
The rare-count limit on its own gives an achievable error. The reconstruction
also rules out improvement from all the remaining data. One cannot simply
discard all neighborhoods with an unusual cycle, since the critical sample
may be almost linear in the graph size. The comparison discards only the
\emph{difference} on those neighborhoods. Similarly there is no assertion
that all the roots are distinct. Conditional on a single graph the sampled
anonymous types have a product law regardless of the number of collisions.

\accentbox{\textbf{\color{ink}Why use one graph?}
For a simple illustration, toss a fair coin to choose the graph on
page~\pageref{check} or the same graph with $x$ isolated. Both have five
eligible roots among six. A pair of independent uniform draws from the
chosen graph reports two isolates with probability
$\tfrac12(1/6)^2=1/72$. Choosing a new graph for each draw gives
$(1/12)^2=1/144$. In general the difference between $\E[p_G(z)^2]$
and $(\E p_G(z))^2$ is precisely $\Var(p_G(z))$.}

\lead{Limitations.}
The inverse may require generating a whole graph. The proof gives no useful sample size
at which the limiting risk is accurate. Nor does it estimate nuisance
parameters. Knowing the times, retaining a common naming, increasing the
radius or deleting the induced edges at the boundary changes the experiment.
Page~\pageref{finite} gives a finite counterexample to exact sufficiency.

\partpage{At a fixed size, other features can help}\label{finite}

The equivalence in Theorem~\ref{main} is asymptotic. Start from a single
edge and take $\lambda=1,\ \varphi=1/2,\ r=1/4$. At $n=4$ no root
can belong to $\K$, but one radius-two view already distinguishes the
two laws with positive advantage.

\lead{A four-clique.}
The chance that the first three vertices form a triangle is the
same under both rules. Given the guide and $\tau$, the two link
probabilities are $(1+r)/2\pm r\tau/2$. Their product has mean
$((1+r)^2-r^2\varphi^2)/4=99/256$. Given the triangle, the three
next probabilities have common part $(1+2r)/3$ and deviations
$r\tau(-2/3,1/3,1/3)$, up to permutation. In the product the
linear term cancels and the quadratic terms agree in mean. Thus
\[
 \PP_\HH(K_4)-\PP_\EE(K_4)=
 \frac{99}{256}\,\frac{-2r^3}{27}(\varphi^2-\varphi^3)
 =-\frac{11}{196608}.
\]
The event is visible from every root. In particular a statistic that
is always zero loses information here.

\lead{The full laws for two draws.}
We also computed the entire distribution for several small graphs.
Entries give total variation distances for two draws in units of $10^{-8}$,
rounded to the nearest integer. A larger distance means a smaller
optimal sum of errors.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & Centers & All five roles & Full report & Two fresh graphs\\
\midrule
4 & 0 & 0 & 27,551 & 37,673\\
5 & 6,093 & 8,447 & 43,597 & 58,833\\
6 & 10,651 & 15,119 & 62,846 & 88,257\\
\bottomrule
\end{tabular}
\end{center}

The last column changes the experiment by generating a new graph
for each draw. It uses $(\E p_G)^{\otimes2}$ instead of
$\E[p_G^{\otimes2}]$. In all three examples it overstates the
information in two observations from one graph.

\lead{How to reproduce the comparison.}
At each size $j$, average the product of link and nonlink probabilities
over $h$ and $\tau$ for every row. With $q=1/r$, a common denominator
is $4j(2qj)^j$. Enumerate the graph laws recursively. Encode each
induced ball by its size and the least adjacency string among orders
fixing the root first and grouping the other vertices by distance
and induced degree. These classes are invariant, and equal strings
give an isomorphism. Average the ordered conditional products with
the graph weights. The code also verifies that forgetting draw order
preserves total variation here, as the order given the multiplicities
is uniform under either rule.

At $n=5$ a single copy uses the whole graph, so either all roots
qualify or none do. This explains why additional draws cannot
increase the information in the five-role count at that size.

\partpage{Testing membership in the reported ball}\label{check}
A ball can contain all six edges of a copy that misses the root.
In the example below the extra vertex $x$ is at distance at most two
from every vertex. Its only neighbors, $h$ and $u$, have just $x$ in
common. It cannot be a common neighbor in a copy. With only two links,
it cannot be a center either.

\begin{center}
\begin{tikzpicture}[every node/.style={font=\sffamily\small},
  dot/.style={circle,draw=ink,thick,minimum size=6.4mm,inner sep=0pt,fill=white}]
  \coordinate(h) at (0,1.1); \coordinate(y) at (4,1.1);
  \coordinate(x) at (-.08,2.8);
  \foreach \v/\z in {u/2.2,v/1.1,w/0}{
    \coordinate(\v) at (2,\z);
    \draw[base] (h)--(\v)--(y);
  }
  \draw[add] (h)--(x)--(u);
  \foreach \v in {h,y,u,v,w}\node[dot] at (\v){$\v$};
  \node[dot,fill=pop,draw=pop,text=white] at (x){$x$};
  \node[anchor=west,text=ink,font=\sffamily\bfseries\small] at (5.35,2.72){Four draws from this graph};
  \foreach \pos/\v/\s in {0/x/0,1/v/1,2/v/1,3/h/1}{
     \node[text=ink] at (7.5+\pos*1.08,1.90){$\v$};
     \node[text=slate] at (7.5+\pos*1.08,1.15){$\s$};
  }
  \node[anchor=west,text=slate] at (5.35,1.90){Root};
  \node[anchor=west,text=slate] at (5.35,1.15){Hit};
  \draw[rulecolor] (5.48,.74)--(11.2,.74);
  \node[anchor=west,text=ink] at (5.35,.27){Three hits, including both draws of $v$};
\end{tikzpicture}
\end{center}
\sketch{What the observer gets.}{The names here are for explaining the example.
Each root comes with its own report, and the two draws of $v$ carry no
shared identifier. The count requires no matching between reports.}

\lead{Visibility.}
For each simple graph on at most six labeled vertices, form every induced
ball and apply the two root tests on page~\pageref{ex}. Independently
enumerate the six required edges for every choice of centers and leaves
in the entire graph. The answers for each possible root agree.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Vertices & Graphs & Rooted observations & Hit & Leaf only\\
\midrule
5 & 1,024 & 5,120 & 530 & 255\\
6 & 32,768 & 196,608 & 59,136 & 22,920\\
\bottomrule
\end{tabular}
\end{center}
There were 5,872 graphs on six vertices with multiple copies. Summing five
times the copy count in place of the number of distinct eligible roots over
all six-vertex graphs would add 94,464 spurious incidences. This is why
the distinct-vertex comparison in Section~\ref{ex} is needed.

On six vertices, accepting a copy anywhere in a ball would add 3,300
false positives. The program \texttt{checks/observe.py} takes local neighbor
sets and one distinguished root per draw. It also tests the example above
under all $720$ permutations of its vertex names for each of the three
roles represented by $h,v,x$.

\lead{Conditional checks.}
At $\lambda=1,\ \varphi=1/2,\ r=1/5$ we enumerated all 64 old graphs on
four vertices and all 16 potential new rows. Direct probabilities agreed
with the signed expansion on all 1,024 atoms. Its absolute bound held as
well. The conditional calculation in \eqref{chancecond} agreed with direct
enumeration in 7,168 cases. Omitting the chance exclusion failed in 5,504,
omitting the denominator adjustment in 1,664, and replacing the shared
variable by its mean before taking powers in 832. The code also checks
9,216 views after edge deletions and 625 sequences of ordered draws.

\partpage{Scope and supporting results}\label{scope}
\lead{Which observation?}
Theorem~\ref{main} answers the critical-sample question in Section~10.6
of \refA\ for radius two with separate names. One draw can reveal a
whole copy. In the radius-one experiment of \cite{overlaps}, common names
let an observer reconstruct a pattern across draws. Its comparison uses a
pair count and a degree score. The data here carry no identities across
observations, even when their vertex sets overlap.

\lead{Results used from \refA.}
The arguments above invoke the following estimates for the model on
page~\pageref{model}. All orders are fixed. The bounds hold for sufficiently
small rates, including the comparison at rate $2r$ in Lemma~\ref{forest}.
\begin{itemize}
\item Lemma~4 bounds the weighted absolute difference between arrival
rows by the nonnegative third-order expression on page~\pageref{shape}.
Lemmas~5 and~6 give the uniform degree moments and connected pattern
bounds for bounded walks, also under a deterministic schedule of guide laws.
\item Section~5 supplies the coupling that changes one arrival. Lemma~17
bounds the initial marks at $r\le 1/10$. Lemma~16 propagates the bound at
$r\le r_0(5)$. The largest marked tree used here has five edges.
\item Section~6, equation (6.3), gives the $L^1$ limit for copied triples.
It uses the degree estimates in Section~4. Lemma~19 bounds all other new
copies in expectation. Proposition~18 and the argument following it
give the center count and its Poisson limit.
\end{itemize}

\lead{Checking the numbers.}
The numerical error sums on page~\pageref{example} use rational enclosures.
For each integer mean $x$ there, sum $x^i/i!$ through $i=120$. The residual
is at most the next term divided by $1-x/122$. Invert the two bounds
to enclose $e^{-x}$. The likelihood crossing can then be checked at the two
adjacent integers and both lower tails summed exactly up to these bounds.
The same bounds give the plotted masses. The finite graph calculations
use integers and rational numbers throughout. These checks illustrate the
statements and test the formulas at small sizes.

\partpage{Earlier work}\label{earlier}

\lead{Balls around random vertices.}
The law of the ball around a uniformly random vertex is a standard local
description of a sparse graph. Benjamini and Schramm~\cite{bs} use it to
define limits of graphs. Such balls also help to decide what can be tested
with few questions. In the model of Goldreich and Ron~\cite{gr} the degrees
are bounded, and an algorithm asks for neighbors of vertices to tell graphs
with a property from graphs that are far from having it. For this model
Benjamini, Schramm and Shapira~\cite{bss} show that a bounded number of
sampled balls separates two families of graphs if the laws of their balls at
some radius stay a fixed distance apart. In our problem the two laws approach one another as
$r\to0$, and the degrees have no fixed bound. The question is then how many
draws are needed at each rate, and how small the error can be at the
critical number.

\lead{The position of the root in the pattern.}
Two vertices of a pattern have the same role if a symmetry of the pattern
takes one to the other. In $\K$ there are two roles, with two centers and
three common neighbors. Pr\v{z}ulj~\cite{prz} counts, for each connected
pattern on two to five vertices and each role, how often every vertex of a
network plays that role. Networks are then compared through the
distributions of these counts. The patterns there are induced subgraphs,
while a copy here may have further edges among its vertices. The roles are
also merged here. A ball of radius two shows the whole copy from each of the
five positions, and Theorem~\ref{main} says that in the stated limit the
rest of the report does not improve the test.

\lead{Patterns seen from sampled vertices.}
Klusowski and Wu~\cite{kw} ask how many vertices of a fixed graph one must
sample to estimate the number of copies of a small pattern. In one of their
two schemes a sampled vertex shows all its links. They point out that with a
second step a single sampled vertex can show a whole triangle, and they leave
larger radii open. The five views of $\K$ are an instance of the same
effect. The problem here is a different one. The graph is random, and the
test decides between two rules for its growth.

\lead{Recovering a report from a statistic.}
Le Cam~\cite{lecam} compares experiments by asking how well a randomized
procedure can turn one into the other. Theorem~\ref{main} is a comparison
of this kind. One direction counts hits, and it is classical that rare hits
among many draws are nearly Poisson. The other direction has to restore all
the remaining details of the report without knowing the rule. Most of this
paper is about that step.

\lead{Rules for growth.}
Section~12 of \refA\ describes earlier models of growth by copying. The
part on earlier work in~\cite{overlaps} describes tests between growth rules,
tests based on rare patterns and limits with a Gaussian and a Poisson part.

\section*{A note on process}
{\small Learned Response Labs is a research collaboration between the author
and AI systems. Adam Guetz directed the research. OpenAI Codex and Anthropic
Claude Code contributed to the mathematics and checked earlier arguments.
Codex prepared this manuscript and the finite calculations. Claude Code
developed a separate argument for the converse and wrote Section~\ref{earlier}. The results here and the
inputs from \refA\ are proof candidates. This manuscript has had no external
review and makes no claim of priority.\par}
\end{document}